\documentclass[11pt]{article}
\usepackage[margin=0.95in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,needspace,placeins,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}

\definecolor{holdsG}{RGB}{24,130,62}
\definecolor{unknownG}{gray}{0.82}
\definecolor{boxFill}{RGB}{238,244,252}
\definecolor{boxEdge}{RGB}{45,95,155}
\definecolor{warnFill}{RGB}{253,242,240}
\definecolor{warnEdge}{RGB}{180,55,45}
\definecolor{okFill}{RGB}{228,247,234}
\definecolor{okEdge}{RGB}{36,138,72}

\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}

\hypersetup{
  pdftitle={Deterministic Exact Matching in Subexponential Time},
  pdfauthor={Dave Goel}
}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PERM}{\operatorname{PERM}}
\newcommand{\Pf}{\operatorname{Pf}}
\newcommand{\NW}{\operatorname{NW}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\expTwo}{\exp_2}

\title{\vspace{-2.0\baselineskip}Deterministic Exact Matching in Subexponential Time}
\author{Dave Goel}
\date{\small\vspace{-0.4\baselineskip}\href{https://doi.org/10.5281/zenodo.24587197}{November 26, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/RIDWD.MANIW}{mathpreprints.org/RIDWD.MANIW}}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}
\maketitle
\vspace{-1.0\baselineskip}
\begin{abstract}
Writing $\expTwo(t):=2^t$, on general $n$-vertex graphs ($n\ge 2$) we give a deterministic algorithm running in time $\expTwo(\expTwo(K'(\log_2 n)^{3/4}))=2^{n^{o(1)}}$ (for a constant $K'>0$) for the \emph{Exact Matching} problem posed by Papadimitriou and Yannakakis (1982)---given a graph with red and blue edges and an integer $k$, decide whether it contains a perfect matching with exactly $k$ red edges, and output one if it exists---and likewise (with $K'$ depending on~$C$) for finding a perfect matching of prescribed integer weight when edge weights lie in $[-n^C,n^C]$ or prescribed label sum in any finite abelian group of order at most $n^C$ ($C>0$). Mulmuley, Vazirani, and Vazirani placed Exact Matching in randomized parallel and polynomial time ($\mathsf{RNC}\subseteq\mathsf{RP}$) in 1987, yet on general $n$-vertex graphs no deterministic subexponential ($2^{o(n)}$) algorithm was known before the November~2026 permanent lower bounds. For low-degree integer polynomial identity testing (PIT) on arithmetic circuits over $\Z$ of encoding length at most $s\ge 2$ computing polynomials of total degree and coefficient bit-length at most $s$, the same method runs in deterministic time $\expTwo(\expTwo(K(\log_2 s)^{3/4}))=2^{s^{o(1)}}$ (for a constant $K>0$). These bounds are based on the November~2026 permanent lower bound of Anthropic, or independently that of OpenAI; the stronger OpenAI bound further sharpens the Exact Matching time to $\expTwo(\expTwo(O((\log_2 n)^{1/2}\log_2\log_2(n+2))))$. Whereas Kabanets and Impagliazzo (2004) with division-free Pfaffians already convert any superpolynomial permanent lower bound into deterministic time $2^{n^\varepsilon}$ for each fixed $\varepsilon>0$, our explicit quantitative hardness--randomness tradeoff and unified division-free Pfaffian circuit over integral group rings sharpen this uniformly into $2^{n^{o(1)}}$ and extend it to arbitrary polynomial-order finite abelian groups.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{6.9}{7.9}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_papadimitriou-yannakakis-1982-exact-matching/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{1pt}\raggedright
\item \textbf{2026-11-27, 11:50 UTC} --- v2.00: \href{https://doi.org/10.5281/zenodo.24587197}{doi:10.5281/zenodo.24587197} (latest \href{https://doi.org/10.5281/zenodo.24587196}{24587196}) $\cdot$ \href{https://github.com/david44hello/paper_papadimitriou-yannakakis-1982-exact-matching/tree/v2.00}{GitHub v2.00}
\item \textbf{2026-11-27, 13:17 UTC} --- v2.10: \href{https://doi.org/10.5281/zenodo.24589726}{doi:10.5281/zenodo.24589726}
\item \textbf{2026-12-02, 00:49 UTC} --- v2.20: \href{https://doi.org/10.5281/zenodo.24734538}{doi:10.5281/zenodo.24734538} $\cdot$ \href{https://github.com/david44hello/paper_papadimitriou-yannakakis-1982-exact-matching/tree/v2.20}{GitHub v2.20} $\cdot$ \href{https://hexagonmath.org/2611.01193}{Hexagon 2611.01193}
\item \textbf{2026-12-23, 17:00 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25573903}{doi:10.5281/zenodo.25573903} $\cdot$ \href{https://github.com/david44hello/paper_papadimitriou-yannakakis-1982-exact-matching/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_papadimitriou-yannakakis-1982-exact-matching/tree/v2.20/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-11-29-000009} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-11-29-000009&version=1} registers 5 selected statements, test correctness and evaluation count of~Theorem~1 and decision and witness recovery of~Theorem~2 parts~a--c, on tag \url{https://github.com/david44hello/paper_papadimitriou-yannakakis-1982-exact-matching/tree/v2.01/lean} ). 34 of 35 checked statements are proved unconditionally (32 self-contained statements covering the design of~Lemma~2.1, root-finding circuit existence and~Lemma~2.2, test correctness and evaluation counts of~Theorem~1 under the stated permanent lower bound, the group-ring Pfaffian identity and division-free circuit of~Proposition~3.1, the decision, witness-recovery, and evaluation-count reductions of~Theorem~2 parts~a--c under that bound, Remark~2, and supporting steps, together with 2 declarations of~Corollary~1 proved via a locally checked Lean~4 port of~Anthropic's permanent lower bound~\cite{A26}), and 1 (the parameter tradeoff, test correctness, and evaluation-point bound of~Remark~1) is proved from OpenAI's permanent lower bound~\cite{O26}, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Theorem~A, the deterministic running-time and polynomial-time constructibility clauses of~Theorems~1 and~2, Corollary~1, Remark~1, Lemma~2.1, and~Proposition~3.1, the standalone OpenAI-to-H paragraph after~Corollary~1, and the randomized and parallel complexity remarks of~Table~1 are not formalized as stated.}
}
\setcounter{footnote}{2}

\noindent{\small\textit{2020 Mathematics Subject Classification:} Primary 68Q15; Secondary 68W20, 05C70, 68Q25.}\par
\noindent{\small\textit{Keywords:} Exact Matching, polynomial identity testing, derandomization, permanent lower bounds, Kabanets--Impagliazzo, Pfaffian, finite abelian groups.}\par

\section{Introduction}

In 1982 Papadimitriou and Yannakakis~\cite{PY82} introduced the \emph{Exact Matching} problem: given a graph $G=(V,E)$ on $n$ vertices whose edges are colored red and blue (with red edge set $R\subseteq E$) and an integer $k$, decide whether one can pair up all vertices along disjoint edges---a \emph{perfect matching}---using exactly $k$ red edges, and find such a matching if one exists. They conjectured the problem to be $\mathsf{NP}$-complete. Five years later, Mulmuley, Vazirani, and Vazirani~\cite{MVV87} introduced the Isolation Lemma and gave a fast randomized parallel ($\mathsf{RNC}\subseteq\mathsf{RP}$) algorithm for Exact Matching, and Camerini, Galbiati, and Maffioli~\cite{CGM92} extended this algebraic method to weighted and matroid-intersection variants. More than four decades after its introduction, Exact Matching remains one of the very few natural combinatorial problems solvable quickly with random coin flips ($\mathsf{RP}$) yet not known to lie in deterministic polynomial time ($\mathsf{P}$). It is highlighted as a central open problem in Svensson and Tarnawski's FOCS~2017 Best Paper~\cite[Section~1]{ST17} and by El~Maalouly, Steiner, and Wulf~\cite{ESW23}, much like \emph{Polynomial Identity Testing} (PIT)---deciding whether a compact arithmetic circuit computes the identically zero polynomial (in $\mathsf{coRP}$, randomized polynomial time with one-sided error)---which Shpilka and Yehudayoff~\cite[Chapter~4]{SY10}, Saxena~\cite{Sax14}, and Wigderson~\cite[Chapters~7 and~12]{Wig19} single out as one of the premier open testbeds for derandomization.

\begin{figure}[t!]
\centering
\begin{tikzpicture}[x=0.86cm,y=0.78cm,font=\small]
\pgfmathsetmacro{\xP}{0.0}
\pgfmathsetmacro{\xQP}{1.7}
\pgfmathsetmacro{\xOAI}{2.8}
\pgfmathsetmacro{\xSub}{4.3}
\pgfmathsetmacro{\xEps}{6.7}
\pgfmathsetmacro{\xExp}{9.3}
\pgfmathsetmacro{\xMax}{10.5}

\node[anchor=base, font=\footnotesize] at (\xP, 4.70) {$\mathsf{P}$};
\node[anchor=base, font=\footnotesize] at (4.15, 4.70) {general $n$-vertex graphs (deterministic time)};
\node[anchor=base, font=\footnotesize] at (\xExp+0.35, 4.70) {subset DP $2^{\Theta(n)}$};

\fill[unknownG] (\xP, 3.65) rectangle (\xExp, 4.25);
\fill[holdsG] (\xExp, 3.65) rectangle (\xMax, 4.25);
\draw (\xP, 3.65) rectangle (\xMax, 4.25);
\node[left, inner sep=5pt, align=right, font=\footnotesize] at (\xP, 3.95) {\textbf{Before Nov.\ 2026}\\[-1pt]\scriptsize \cite{PY82,MVV87,ESW23,Sil25}};

\fill[unknownG] (\xP, 2.50) rectangle (\xEps, 3.10);
\fill[holdsG] (\xEps, 2.50) rectangle (\xMax, 3.10);
\draw (\xP, 2.50) rectangle (\xMax, 3.10);
\node[left, inner sep=5pt, align=right, font=\footnotesize] at (\xP, 2.80) {\textbf{KI\,\cite{KI04} + Pfaffian\,\cite{MSV04} + \cite{A26}}\\[-1pt]\scriptsize for each fixed $\varepsilon>0$};

\fill[unknownG] (\xP, 1.35) rectangle (\xSub, 1.95);
\fill[holdsG] (\xSub, 1.35) rectangle (\xMax, 1.95);
\draw (\xP, 1.35) rectangle (\xMax, 1.95);
\node[left, inner sep=5pt, align=right, font=\footnotesize] at (\xP, 1.65) {\textbf{This paper + Anthropic \cite{A26}}\\[-1pt]\scriptsize Thm.~\ref{thm:mainA}(a); Cor.~\ref{cor:a26}};

\fill[unknownG] (\xP, 0.20) rectangle (\xOAI, 0.80);
\fill[holdsG] (\xOAI, 0.20) rectangle (\xMax, 0.80);
\draw (\xP, 0.20) rectangle (\xMax, 0.80);
\node[left, inner sep=5pt, align=right, font=\footnotesize] at (\xP, 0.50) {\textbf{This paper + OpenAI \cite{O26}}\\[-1pt]\scriptsize Thm.~\ref{thm:mainA}(b); Rem.~\ref{rem:o26}};

\draw[line width=1.2pt] (\xP, -0.18) -- (\xP, 4.50);
\draw[line width=1.2pt] (\xExp, -0.18) -- (\xExp, 4.50);
\draw[densely dashed, line width=0.75pt] (\xEps, -0.18) -- (\xEps, 2.50);
\draw[densely dashed, line width=0.75pt] (\xSub, 0.80) -- (\xSub, 1.35);
\draw[densely dashed, line width=0.75pt] (\xSub, -0.18) -- (\xSub, 0.20);
\draw[densely dashed, line width=0.75pt] (\xOAI, -0.18) -- (\xOAI, 0.20);

\node[font=\scriptsize] at (4.65, 3.95) {no deterministic $2^{o(n)}$ known \ (in $\mathsf{RNC}\subseteq\mathsf{RP}$~\cite{MVV87})};
\node[font=\footnotesize] at (3.35, 2.80) {open};
\node[fill=okFill, draw=holdsG!65, line width=0.4pt, inner sep=1.7pt, rounded corners=1pt, right, font=\scriptsize] at (\xEps+0.18, 2.80) {$2^{n^\varepsilon}\ (\forall\varepsilon>0)$};
\node[font=\footnotesize] at (2.15, 1.65) {open};
\node[fill=okFill, draw=holdsG!65, line width=0.4pt, inner sep=1.7pt, rounded corners=1pt, right, font=\scriptsize] at (\xSub+0.20, 1.65) {$\exp_2(\exp_2(O((\log n)^{3/4})))$};
\node[font=\footnotesize] at (1.40, 0.50) {open};
\node[fill=okFill, draw=holdsG!65, line width=0.4pt, inner sep=1.7pt, rounded corners=1pt, right, font=\scriptsize] at (\xOAI+0.20, 0.50) {$\exp_2(\exp_2(O((\log n)^{1/2}\log\log(n+2))))$};

\filldraw[fill=holdsG, draw=black, line width=0.9pt] (\xEps, 2.80) circle (3.3pt);
\filldraw[fill=holdsG, draw=black, line width=1pt] (\xSub, 1.65) circle (3.6pt);
\filldraw[fill=holdsG, draw=black, line width=1pt] (\xOAI, 0.50) circle (3.6pt);

\draw[->,>=stealth,thick] (\xP, -0.18) -- (\xMax, -0.18);
\foreach \x/\lbl in {0.0/$n^{O(1)}$, 1.7/$2^{\mathrm{polylog}(n)}$, 6.7/$2^{n^{\varepsilon}}$, 9.3/$2^{\Theta(n)}$} {
  \draw (\x, -0.11) -- (\x, -0.25);
  \node[anchor=base, font=\footnotesize] at (\x, -0.62) {\lbl};
}
\draw[decorate,decoration={brace,mirror,amplitude=3.3pt},thick] (2.55,-0.28) -- (4.65,-0.28)
  node[midway, below=2.5pt, font=\footnotesize] {$2^{n^{o(1)}}$ band};

\fill[holdsG] (1.6, -1.55) rectangle (2.00, -1.27); \draw (1.6, -1.55) rectangle (2.00, -1.27);
\node[right, font=\scriptsize] at (2.10, -1.41) {holds (deterministic time)};
\fill[unknownG] (7.2, -1.55) rectangle (7.60, -1.27); \draw (7.2, -1.55) rectangle (7.60, -1.27);
\node[right, font=\scriptsize] at (7.70, -1.41) {open};
\end{tikzpicture}
\caption{Deterministic time complexity of Exact Matching (and polynomially bounded integer-weight and polynomial-order abelian-group perfect matching) on general $n$-vertex graphs (schematic monotone scale, $\expTwo(t)=2^t$, $\log=\log_2$). Green marks proved deterministic time regimes; gray marks open regimes. Before November~2026, deterministic algorithms stopped at $2^{\Theta(n)}$ subset dynamic programming (DP), though $\mathsf{RNC}\subseteq\mathsf{RP}$ has been known since 1987~\cite{MVV87}. Combining Kabanets--Impagliazzo~\cite{KI04} and division-free Pfaffians~\cite{MSV04} with Anthropic's permanent lower bound~\cite{A26} gives $2^{n^\varepsilon}$ for every fixed $\varepsilon>0$ (for Exact Matching and polynomially bounded integer weights); Theorem~\ref{thm:mainA}(a) uniformly sharpens this into the $2^{n^{o(1)}}$ band, together with witness recovery, and extends to arbitrary polynomial-order abelian groups; Theorem~\ref{thm:mainA}(b) (based on OpenAI's bound~\cite{O26}) sharpens the bound further to $\expTwo(\expTwo(O((\log n)^{1/2}\log\log(n+2))))$.}
\label{fig:before_after}
\end{figure}

\subsection*{Earlier work}
For \emph{ordinary} and \emph{minimum-weight} perfect matching, deterministic algorithms have long been known in $\mathsf{P}$ and, more recently, in deterministic quasi-$\mathsf{NC}$ (polylogarithmic parallel depth with $2^{(\log n)^{O(1)}}$ processors), first for bipartite graphs~\cite{FGT16} and then for general graphs~\cite{ST17}. Those techniques isolate an extremal (minimum-weight) face of the matching polytope---essentially finding the single cheapest perfect matching---and do not access intermediate weight slices such as $|M\cap R|=k$ for a perfect matching~$M$, where the target count lies strictly between the minimum and maximum possible.

For Exact Matching and its modular generalization---finding a perfect matching $M$ whose edge-label sum $w(M)$ in a finite abelian group $\Gamma$ equals a prescribed target $\gamma^*\in\Gamma$---deterministic polynomial-time algorithms are known only in restricted settings: for $\Gamma=\Z_2$ (prescribed parity of red edges) on bipartite graphs~\cite{AWZ17} and general graphs~\cite{ESW23}; for \emph{avoiding} a single forbidden residue or coset ($w(M)\neq\gamma^*$) on bipartite~\cite{HIMOS24} and general~\cite{Sil25} graphs; and on restricted graph families such as planar, bounded-genus, bounded-treewidth, and bounded bipartite-independence-number graphs (see~\cite{ESW23} and references therein). On general $n$-vertex graphs, however, no deterministic algorithm running in subexponential time $2^{o(n)}$ was known before November~2026 for Exact Matching, nor even for singleton targets in $\Gamma=\Z_3$ or $\Gamma=\Z_2\times\Z_2$.

On the algebraic side, Kabanets and Impagliazzo~\cite[Theorem~7.7]{KI04} proved that any superpolynomial arithmetic circuit lower bound for the permanent already implies deterministic subexponential time $2^{s^\varepsilon}$ (for every fixed $\varepsilon>0$, with thresholds depending on $\varepsilon$) for PIT on low-degree integer circuits, while exponential lower bounds imply quasi-polynomial ($2^{\poly(\log s)}$) PIT. Combined with the division-free Pfaffian circuits (a matching-counting matrix invariant) of Mahajan, Subramanya, and Vinay~\cite{MSV04}, any superpolynomial permanent lower bound therefore already places Exact Matching and polynomially bounded integer-weight matching in deterministic time $2^{n^\varepsilon}$ for every fixed $\varepsilon>0$. In November~2026, Claude (Anthropic)~\cite[Theorem~1.1]{A26} (with a Lean~4 formalization of this bound) and OpenAI~\cite[Theorem~1.1]{O26} (whose Lean~4 files cover the qualitative superpolynomial statement rather than the explicit rate) posted preprints proving superpolynomial arithmetic circuit lower bounds for the permanent over every field of characteristic other than~$2$: $\mu^{c(\log\mu)^{1/3}}$ gates in~\cite{A26} (explicitly noting in Section~1.2 that the PIT consequences via~\cite{KI04} had not yet been worked out) and $\exp(c_O(\ln\mu)^2/(\ln\ln\mu)^2)$ gates (for a constant $c_O>0$) in~\cite{O26}; neither preprint has yet been refereed.

Building on these bounds, this paper contributes two things: (i)~we work out the quantitative tradeoff explicitly (with a finite-field design, an explicit modulus $2^B$, and exact circuit-model transfer), uniformly sharpening $2^{s^\varepsilon}$ to $2^{s^{o(1)}}=\expTwo(\expTwo(K(\log s)^{3/4}))$ based on~\cite{A26} (or independently~\cite{O26}) and to $\expTwo(\expTwo(K''(\log s)^{1/2}\log\log(s+2)))$ based on~\cite{O26} (for constants $K,K''>0$), sitting strictly between the two benchmark regimes of~\cite[Theorem~7.7]{KI04}; and (ii)~we give a unified division-free Pfaffian reduction over the integral group ring $\Z[\Gamma]$ that avoids factorial-sized interpolation multipliers and handles Exact Matching (with witness recovery), bounded integer weights, and arbitrary polynomial-order finite abelian groups $\Gamma$ in deterministic time $2^{n^{o(1)}}$. These derandomization results lie in algebraic and combinatorial complexity; they do not bear on $\mathsf{P}$ versus $\mathsf{NP}$.

\subsection*{Main results and circuit models}
Throughout the paper, all logarithms are to base~$2$ ($\log:=\log_2$), $\expTwo(t):=2^t$, and $\exp(t):=e^t$. Following~\cite[Section~2.3]{KI04}, an \emph{arithmetic circuit over $\Z$} has input variables, integer constants written in binary, and binary gates $+$, $-$, and $\times$; its \emph{encoding length} is the total number of bits required to specify the circuit, which bounds both its number of gates and the total bit-length of all integer constants inside the circuit. (Bounding gate count alone would allow a constant-size circuit to hide arbitrarily large constants that no subexponential algorithm could even read.) Following~\cite[Section~1.3]{A26}, an \emph{arithmetic circuit over $\Q$} is a finite list of formal polynomials in $\Q[x_1,\dots,x_m]$ where each entry is a variable, an arbitrary rational constant $a\in\Q$, or the sum or product of two earlier entries; its \emph{size} is the number of entries (gates), with each constant counted as one gate regardless of bit-length. For $\mu\ge 1$, let $\PERM_\mu(X)=\sum_{\sigma\in S_\mu}\prod_{i=1}^\mu X_{i,\sigma(i)}$ be the $\mu\times\mu$ \emph{permanent} polynomial in $\mu^2$ variables---the signless counterpart of the determinant.

Our headline deterministic algorithms for Exact Matching, its weighted and abelian-group generalizations, and low-degree integer PIT are summarized in Theorem~\ref{thm:mainA}, which follows directly from our general quantitative derandomization results (Theorems~\ref{thm:pit} and~\ref{thm:exact}) combined with the November~2026 permanent lower bounds~\cite{A26,O26}.

\needspace{16\baselineskip}
\begin{maintheorem}[Deterministic Exact Matching and PIT in $2^{n^{o(1)}}$ time]\label{thm:mainA}
There exist universal constants $K,K',K'',K'''>0$, and for every constant $C>0$ constants $K'_C,K'''_C>0$, such that:
\begin{enumerate}
\item[\textup{(a)}] \emph{Based on Anthropic's bound~\cite[Theorem~1.1]{A26} (or independently OpenAI's~\cite[Theorem~1.1]{O26}):}
\begin{itemize}\setlength{\itemsep}{2pt}
\item Low-degree integer PIT---deciding whether an arithmetic circuit over $\Z$ of encoding length at most $s\ge 2$ computing a polynomial of total degree and coefficient bit-length at most $s$ is identically zero---runs in deterministic time $\expTwo(\expTwo(K(\log s)^{3/4}))=2^{s^{o(1)}}$.
\item On every graph $G$ on $n\ge 2$ vertices, Exact Matching (decision and witness recovery) runs in deterministic time $\expTwo(\expTwo(K'(\log n)^{3/4}))=2^{n^{o(1)}}$, and finding a perfect matching of prescribed total integer weight (for edge weights in $[-W,W]$ with $W\le n^C$) or of prescribed label sum in any finite abelian group $\Gamma$ with $|\Gamma|\le n^C$ runs in deterministic time $\expTwo(\expTwo(K'_C(\log n)^{3/4}))=2^{n^{o(1)}}$.
\end{itemize}
\item[\textup{(b)}] \emph{Based on OpenAI's bound~\cite[Theorem~1.1]{O26}:} the deterministic running time sharpens to
\[
\expTwo\bigl(\expTwo(K''(\log s)^{1/2}\log\log(s+2))\bigr)
\]
for low-degree integer PIT, to $\expTwo(\expTwo(K'''(\log n)^{1/2}\log\log(n+2)))$ for Exact Matching, and to $\expTwo(\expTwo(K'''_C(\log n)^{1/2}\log\log(n+2)))$ for the bounded-weight ($W\le n^C$) and abelian-group ($|\Gamma|\le n^C$) variants.
\end{enumerate}
\end{maintheorem}

Part~\textup{(a)} of Theorem~\ref{thm:mainA} is proved below as Corollary~\ref{cor:a26} (and, via~\cite{O26}, in the paragraph following it), and Part~\textup{(b)} as Remark~\ref{rem:o26}. To expose the exact quantitative dependence on the permanent lower bound cleanly, we write $\mathsf{H}(c)$ for the following permanent lower-bound property:

\medskip\noindent\textbf{Permanent lower bound $\mathsf{H}(c)$.}
\emph{For a constant $c>0$, there exists an integer $\mu_0\ge 1$ such that for every integer $\mu\ge\mu_0$, every arithmetic circuit over $\Q$ computing $\PERM_\mu$ has strictly more than $\mu^{c(\log\mu)^{1/3}}$ gates.}

\medskip
Theorem~1.1 of~\cite{A26} proves $\mathsf{H}(c)$ for an absolute constant $c>0$ over every field of characteristic other than~$2$, in particular over~$\Q$; Theorem~1.1 of~\cite{O26} independently proves an even stronger lower bound that implies $\mathsf{H}(c)$ for every $c>0$. Our two core technical theorems establish the general quantitative tradeoff and group-ring Pfaffian reduction from $\mathsf{H}(c)$.

\begin{theorem}[Quantitative PIT over $\Z$]\label{thm:pit}
Assume $\mathsf{H}(c)$ for some $c>0$. There is a constant $K>0$ (depending only on $c$ and $\mu_0$) and a deterministic algorithm that, given an integer $s\ge 2$ and an arithmetic circuit $C$ over $\Z$ of encoding length at most $s$ computing a polynomial $f$ of total degree at most $s$ whose coefficients have bit-length at most $s$, decides whether $f\equiv 0$ in time $\expTwo(\expTwo(K(\log s)^{3/4}))$.
\end{theorem}

Note that $\expTwo(\expTwo(K(\log s)^{3/4}))=2^{s^{K/(\log s)^{1/4}}}=2^{s^{o(1)}}$.

\begin{theorem}[Exact Matching, bounded integer weights, and abelian group labels]\label{thm:exact}
Assume $\mathsf{H}(c)$ for some $c>0$. There is a constant $K'>0$ (depending only on $c$ and $\mu_0$), and for every constant $C>0$ a constant $K'_C>0$ (depending only on $c$, $\mu_0$, and $C$), such that the following hold on every graph $G$ on $n\ge 2$ vertices:
\begin{enumerate}
\item[\textup{(a)}] \emph{Exact Matching.} Given a set $R\subseteq E(G)$ of red edges and an integer $k\in\{0,\dots,\lfloor n/2\rfloor\}$ (with out-of-range binary targets rejected immediately by a length check), one can decide whether $G$ has a perfect matching with exactly $k$ red edges, and output one if it exists, in deterministic time $\expTwo(\expTwo(K'(\log n)^{3/4}))=2^{n^{o(1)}}$.
\item[\textup{(b)}] \emph{Bounded integer weights.} Given integer edge weights $w:E(G)\to[-W,W]$ ($W\in\Z_{\ge 0}$) and a target $k\in\Z$ with $|k|\le \lfloor n/2\rfloor W$ (out-of-range targets rejected immediately), one can decide whether $G$ has a perfect matching of total weight $k$, and output one if it exists, in deterministic time $\expTwo(\expTwo(K'(\log(n+W))^{3/4}))$; in particular, in time $\expTwo(\expTwo(K'_C(\log n)^{3/4}))=2^{n^{o(1)}}$ whenever $W\le n^C$.
\item[\textup{(c)}] \emph{Finite abelian group labels.} Given a finite abelian group $\Gamma=\Z_{q_1}\times\cdots\times\Z_{q_r}$ (specified by cyclic orders $q_1,\dots,q_r\ge 2$, or $r=1,q_1=1$ for the trivial group $|\Gamma|=1$), edge labels $w:E(G)\to\Gamma$, and a target $\gamma^*\in\Gamma$, one can decide whether $G$ has a perfect matching with label sum $\gamma^*$, and output one if it exists, in deterministic time $\expTwo(\expTwo(K'(\log(n+|\Gamma|))^{3/4}))$; in particular, in time $\expTwo(\expTwo(K'_C(\log n)^{3/4}))=2^{n^{o(1)}}$ whenever $|\Gamma|\le n^C$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:a26}
By Theorem~1.1 of~\cite{A26} over~$\Q$, the permanent lower bound $\mathsf{H}(c)$ holds for some $c>0$. Hence Theorems~\ref{thm:pit} and~\ref{thm:exact} establish Part~\textup{(a)} of Theorem~\ref{thm:mainA}: low-degree integer PIT, Exact Matching, polynomially bounded integer-weight matching, and polynomial-order finite abelian-group matching on general graphs are all solvable in deterministic time $2^{n^{o(1)}}$ (with $n=s$ in Theorem~\ref{thm:pit}).
\end{corollary}

The permanent lower bound $\mathsf{H}(c)$ also follows independently from~\cite[Theorem~1.1]{O26}: every arithmetic circuit over $\Q$ in the sense above is an exact circuit of no larger size in the model of~\cite{O26} (where variables and scalars are free). By~\cite[Theorem~1.1]{O26}, there exist $c_O>0$ and a threshold $N_0(0)\ge 1$ such that for all $\mu\ge N_0(0)$, every such circuit computing $\PERM_\mu$ has at least $\exp(c_O(\ln\mu)^2/(\ln\ln\mu)^2)$ gates. For $\mu\ge\max(3,N_0(0))$, we have $\ln\mu=(\ln 2)\log\mu$ and $0<\ln\ln\mu=\ln((\ln 2)\log\mu)<\ln\log\mu=(\ln 2)\log\log\mu$, so the base-$2$ exponent $c_O(\ln\mu)^2/((\ln 2)(\ln\ln\mu)^2)$ exceeds $c_O(\log\mu)^2/(\log\log\mu)^2$, which outgrows $\log(\mu^{c(\log\mu)^{1/3}})=c(\log\mu)^{4/3}$ for every $c>0$ and all sufficiently large~$\mu$. The sharper running time of Theorem~\ref{thm:mainA}(b) from~\cite[Theorem~1.1]{O26} is derived in Remark~\ref{rem:o26} at the end of Section~3, once the proofs of Theorems~\ref{thm:pit} and~\ref{thm:exact} are in place.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lllll@{}}
\toprule
Problem ($n$ vertices / length $s$) & Before Nov.\ 2026 & KI\,\cite{KI04}+Pfaff.\,\cite{MSV04}+\cite{A26} & This paper + Anthropic \cite{A26} & Randomized \\
\midrule
Exact Matching ($|M\cap R|=k$, \cite{PY82}) & $2^{\Theta(n)}$ & $2^{n^\varepsilon}\ (\forall\varepsilon>0)$ & $\expTwo(\expTwo(K'(\log n)^{3/4}))$ & $\mathsf{RNC}$~\cite{MVV87} \\
Exact-weight ($|w(e)|\le n^C$) & $2^{\Theta(n)}$ & $2^{n^\varepsilon}\ (\forall\varepsilon>0)$ & $\expTwo(\expTwo(K'_C(\log n)^{3/4}))$ & $\mathsf{RNC}$~\cite{MVV87,CGM92} \\
Abelian-group ($3\le|\Gamma|\le n^C$) & $2^{\Theta(n)}$ & --- & $\expTwo(\expTwo(K'_C(\log n)^{3/4}))$ & $\mathsf{RNC}/\mathsf{RP}$ (Prop.~\ref{prop:pfaffian}) \\
Low-degree int.\ PIT (length $\le s$) & $2^{O(s)}$ (simplex) & $2^{s^\varepsilon}\ (\forall\varepsilon>0)$ & $\expTwo(\expTwo(K(\log s)^{3/4}))$ & $\mathsf{coRP}$ (see~\cite{KI04}) \\
\bottomrule
\end{tabular}
\caption{Before-and-after summary for general graphs and low-degree integer circuits. Every entry in column~4 lies in $2^{n^{o(1)}}$ ($2^{s^{o(1)}}$ for PIT) and sharpens via~\cite{O26} to $\expTwo(\expTwo(O((\log N)^{1/2}\log\log(N+2))))$ ($N=n$; $N=s$ for PIT; Theorem~\ref{thm:mainA}(b), Remark~\ref{rem:o26}). Before November~2026, deterministic bounds stopped at $2^{\Theta(n)}$ subset DP on general graphs and evaluation on the integer simplex $\Delta_s=\{a\in\Z_{\ge 0}^s:\sum_i a_i\le s\}$ of size $\binom{2s}{s}\le 4^s$ for degree-$\le s$ PIT; combining~\cite[Theorem~7.7(i)]{KI04} and~\cite{MSV04} with~\cite{A26} gives $2^{n^\varepsilon}$ (for each fixed $\varepsilon>0$). Among polynomial-order abelian groups ($|\Gamma|\le n^C$), cyclic and bounded-rank groups reduce to Row~2, whereas unbounded rank (such as $\Gamma=\Z_2^{\lfloor\log n\rfloor}$) blows up naive Kronecker integer-weight encoding (packing group coordinates into a single integer) to $n^{\Theta(\log n)}$; combining Proposition~\ref{prop:pfaffian} with~\cite[Theorem~7.7(i)]{KI04} gives $2^{n^\varepsilon}$, while Theorem~\ref{thm:exact}(c) gives $2^{n^{o(1)}}$. For $\Gamma=\Z_2$ parity~\cite{ESW23} and avoiding one forbidden residue/coset~\cite{Sil25}, deterministic polynomial time was already known. In Row~3, decision lies in $\mathsf{RNC}$ via Proposition~\ref{prop:pfaffian} (balanced-tree convolutions modulo a prime $p\in(n,2n]$) and Schwartz--Zippel~\cite[Lemma~2.18]{KI04} (for fixed $\Gamma$, also~\cite{MVV87,CGM92}), and witness recovery lies in $\mathsf{RP}$ by self-reduction; Row~4 lies in $\mathsf{coRP}$ by Schwartz--Zippel~\cite[Section~2.4]{KI04}.}
\label{tab:summary}
\end{table}

\FloatBarrier
\section{Proof of \texorpdfstring{Theorem~\ref{thm:pit}}{Theorem 1}: quantitative PIT from \texorpdfstring{$\mathsf{H}(c)$}{H(c)}}

Why does hardness of the permanent derandomize polynomial identity testing? Rather than plugging random inputs into a circuit $C$, we evaluate $C$ on a small deterministic list of pseudorandom tuples generated by applying the permanent to overlapping slices of a short seed; if $C$ computes a nonzero polynomial yet vanishes on every generated tuple, an algebraic factoring step (Kaltofen's algorithm) would turn $C$ into a small circuit for the permanent, contradicting $\mathsf{H}(c)$. Formally, the proof tracks the Nisan--Wigderson generator of Kabanets and Impagliazzo~\cite[Section~7.2]{KI04}, with an explicit finite-field design, an explicit modulus $2^B$ preventing intermediate coefficient blowup, and a direct verification of circuit-model compatibility between~\cite{KI04} and~\cite{A26}.

\begin{lemma}[Explicit polynomial-graph design]\label{lem:design}
Let $m,n\in\Z_{\ge 1}$ satisfy $\log n < m \le n$ and $n\ge 2$. Let $q=2^r$ be the least power of $2$ with $q\ge m$, and put $l:=mq$. Then $l < 2m^2$, and in deterministic $\poly(n)$ time one can construct sets $S_1,\dots,S_n\subseteq [l]$ such that $|S_i|=m$ for all $i$ and $|S_i\cap S_j|<\log n$ for all $i\neq j$.
\end{lemma}

\begin{proof}
Since $q<2m$, we have $l=mq<2m^2$. To construct the finite field $\F_q$ deterministically, test all $2^r=q<2n$ monic polynomials of degree $r$ over $\F_2$ for divisibility by every non-constant polynomial of degree at most $\lfloor r/2\rfloor$; this takes $O(q^{3/2}\poly(\log q))=\poly(n)$ time and yields an irreducible polynomial defining $\F_q$. Fix an arbitrary subset $A\subseteq\F_q$ of size $m$ and identify $[l]$ with $A\times\F_q$. Set $t:=\lceil \log n/\log q\rceil$. Then $q^t\ge n$, and since $q\ge m>\log n\ge 1$ we have $t-1<\log n/\log q\le\log n$. For each univariate polynomial $h\in\F_q[z]$ of degree less than $t$, define its graph $S_h:=\{(u,h(u)):u\in A\}\subseteq A\times\F_q$. Each $S_h$ has size~$m$. Two distinct polynomials $h\neq h'$ of degree $<t$ agree on at most $t-1$ elements of $A$, so $|S_h\cap S_{h'}|\le t-1<\log n$; because $m>\log n>t-1$, distinct polynomials produce distinct sets $S_h$. There are $q^t\ge n$ such polynomials; enumerating the first $n$ in lexicographic order constructs $S_1,\dots,S_n$ in deterministic $\poly(n)$ time.
\end{proof}

For a family $S_1,\dots,S_n\subseteq[l]$ with $|S_i|=m$ and a polynomial $p\in\Q[x_1,\dots,x_m]$, define the Nisan--Wigderson polynomial map $\NW^p:\Q^l\to\Q^n$ by
\[
\NW^p(a):=\bigl(p(a|_{S_1}),\,\dots,\,p(a|_{S_n})\bigr),
\]
where $a|_{S_i}\in\Q^m$ lists the coordinates of $a$ indexed by $S_i$ in increasing order.

\begin{lemma}[Reconstruction and circuit-model transfer]\label{lem:ki}
There exists an absolute constant $\kappa\ge 1$ with the following property. Let $s\ge 2$, let $f\in\Z[y_1,\dots,y_n]$ be a nonzero polynomial of total degree $d_f$ computable by an arithmetic circuit over $\Z$ of encoding length at most $s$, and let $p\in\Z[x_1,\dots,x_m]$ be a nonzero multilinear polynomial of total degree $d_p$ with $n\ge 2$ and $\log n<m\le n$. Let $b$ bound the bit-lengths of all coefficients of $f$ and $p$, and assume $\max(m,n,d_f,d_p,s,b)\le s$. Let $S_1,\dots,S_n\subseteq[l]$ be the sets of Lemma~\ref{lem:design}, and let $S\subseteq\Q$ satisfy $|S|>d_f d_p$. If $f(\NW^p(a))=0$ for every $a\in S^l$, then $p$ is computable by an arithmetic circuit over $\Q$ (in the sense of~\cite[Section~1.3]{A26}) with at most $s^\kappa$ gates.
\end{lemma}

\begin{proof}
If $d_p=0$, then $p$ is a nonzero integer constant, computable by a single gate ($1\le s^\kappa$). Assume $d_p\ge 1$. This lemma is then~\cite[Lemma~7.6, pp.~35--36]{KI04} over $\F=\Q$, combined with the model translation into~\cite[Section~1.3]{A26}; we check the exact bit-length and model steps carefully.

Since the formal polynomial $f(\NW^p(x_1,\dots,x_l))\in\Z[x_1,\dots,x_l]$ has total degree at most $d_f d_p<|S|$ and vanishes at every $a\in S^l$, multivariate polynomial nonvanishing~\cite[Lemma~2.18]{KI04} implies the formal identity $f(\NW^p(x))\equiv 0$. Define the hybrid polynomials $g_0(y_1,\dots,y_n):=f(y_1,\dots,y_n)$ and, for $1\le j\le n$,
\[
g_j(x_1,\dots,x_l,y_{j+1},\dots,y_n):=f\bigl(p(x|_{S_1}),\dots,p(x|_{S_j}),y_{j+1},\dots,y_n\bigr).
\]
Because $g_0\not\equiv 0$ and $g_n\equiv 0$, there is a least index $i\in\{0,\dots,n-1\}$ with $g_i\not\equiv 0$ and $g_{i+1}\equiv 0$ (forcing $d_f\ge 1$). Since $\deg(g_i)\le d_f d_p$, the integer grid $S_0:=\{0,1,\dots,d_f d_p\}$ has size $d_f d_p+1>\deg(g_i)$; hence by~\cite[Lemma~2.18]{KI04} we can fix all variables $x_k$ ($k\notin S_{i+1}$) and $y_{i+2},\dots,y_n$ to integers in $S_0$ so that the resulting polynomial $g(x_1,\dots,x_m,y)$ (reindexing $x|_{S_{i+1}}$ as $x_1,\dots,x_m$ and $y_{i+1}$ as $y$) is nonzero of degree at most $d_f d_p$, while $g(x_1,\dots,x_m,p(x_1,\dots,x_m))\equiv 0$.

For each $j\le i$, Lemma~\ref{lem:design} gives $|S_j\cap S_{i+1}|<\log n$, so the restricted multilinear polynomial $p_j(x_1,\dots,x_m)$ obtained by substituting values from $S_0$ outside $S_{i+1}$ has at most $2^{\log n}=n$ monomials. Because $p$ is multilinear in $m$ variables (at most $2^m$ monomials) of degree $d_p$ with coefficients of magnitude at most $2^b$, each coefficient of $p_j$ has magnitude at most $M_p:=2^{m+b}(d_f d_p)^{d_p}$, of bit-length $O(m+b+d_p\log(d_f d_p+1))=\poly(m,n,d_f,d_p,s,b)$. Substituting these $i\le n$ explicit polynomials and the constants from $S_0$ into the circuit for $f$ yields a circuit over $\Z$ for $g$ of size (including constant bit-lengths) at most $\poly(m,n,d_f,d_p,s,b)$. Moreover, since $f$ has at most $\binom{n+d_f}{d_f}\le(n+1)^{d_f}$ monomials of degree at most $d_f$ with coefficients of magnitude at most $2^b$ and each $p_j$ has at most $n$ monomials with coefficients of magnitude at most $M_p$, every coefficient of $g$ has magnitude at most $(n+1)^{d_f}\cdot 2^b\cdot (n M_p)^{d_f}$, whose bit-length is $O(b+d_f(\log n+m+b+d_p\log(d_f d_p+1)))=\poly(m,n,d_f,d_p,s,b)$. Applying Kaltofen's factoring theorem~\cite{Kal89} via~\cite[Corollary~7.4, p.~34]{KI04} produces a circuit over $\Q$ computing $p$ of size $\poly(m,n,d_f,d_p,s,b)$ (with a universal polynomial independent of the instance; if a nonzero scalar multiple $c(y-p(x))$ is returned, setting $y=0$ and multiplying by $-c^{-1}$ adds at most $2$ gates).

To pass into the circuit model of~\cite[Section~1.3]{A26}, observe three points. First, Corollary~7.4 of~\cite{KI04} outputs a division-free circuit over $\Q$ (and even if divisions occurred, Strassen's division-elimination theorem~\cite{Str73}---see~\cite[Theorem~2.17]{KI04}---replaces them at polynomial overhead by divisions by nonzero constants only). Second, in~\cite[Section~1.3]{A26} every rational constant $a\in\Q$ is a single gate regardless of bit-length, so each subtraction $u-v=u+(-1)\cdot v$ uses at most $3$ gates and each scalar multiplication $c\cdot u$ or constant division $c^{-1}\cdot u$ ($c\in\Q^\times$) uses at most $2$ gates, increasing gate count by at most a factor of~$3$. Third, because $\Q$ is infinite, a circuit computing $p$ functionally on $\Q^m$ computes $p$ as a formal polynomial in $\Q[x_1,\dots,x_m]$~\cite[pp.~12--13]{KI04}. Absorbing the constant factor into the universal polynomial bound gives at most $s^\kappa$ gates whenever $\max(m,n,d_f,d_p,s,b)\le s$ and $s\ge 2$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  node distance=0.45cm and 0.35cm,
  box/.style={draw=boxEdge, fill=boxFill, rounded corners=2pt, align=center, font=\scriptsize, inner sep=4pt, minimum height=0.98cm},
  warn/.style={draw=warnEdge, fill=warnFill, rounded corners=2pt, align=center, font=\scriptsize, inner sep=4.5pt, minimum height=1.0cm},
  arr/.style={-{Stealth[length=4.5pt]}, thick, draw=boxEdge},
  warr/.style={-{Stealth[length=4.5pt]}, thick, draw=warnEdge}
]
\node[box, text width=2.45cm] (in) {Input $s\ge 2$ and\\circuit $C$ over $\Z$\\$\text{len},\deg f,\text{bits}\le s$};
\node[box, right=of in, text width=3.05cm] (des) {Explicit $\F_q$ design\\$S_1,\dots,S_s\subseteq [l]$\\$l<2\mu^4$, $|S_i\cap S_j|<\log s$};
\node[box, right=of des, text width=3.05cm] (nw) {Enumerate $a\in S^l$\\compute $\NW^{\PERM_\mu}(a)$\\via Ryser ($2^\mu\poly(s)$)};
\node[box, right=of nw, text width=3.15cm] (eval) {Evaluate $C$ at\\$\NW^{\PERM_\mu}(a)$ mod $2^B$\\($B=O(s^{3/2}\log s)$)};

\draw[arr] (in) -- (des);
\draw[arr] (des) -- (nw);
\draw[arr] (nw) -- (eval);

\node[warn, below=0.50cm of eval, text width=3.15cm] (all0) {All evaluations $=0$\\yet $f\not\equiv 0$};
\node[warn, left=0.65cm of all0, text width=4.0cm] (hyb) {Hybrid + Kaltofen~\cite{KI04}\\(Lemma~\ref{lem:ki}): $\Q$-circuit for\\$\PERM_\mu$ of size $\le s^\kappa$};
\node[warn, left=0.65cm of hyb, text width=4.2cm] (con) {Choice of $\mu$ gives\\$s^\kappa\le\mu^{c(\log\mu)^{1/3}}$ ($\mu\ge\mu_0$),\\contradicting $\mathsf{H}(c)$};

\draw[warr] (eval) -- (all0);
\draw[warr] (all0) -- (hyb);
\draw[warr] (hyb) -- (con);
\end{tikzpicture}
\caption{Architecture of Theorem~\ref{thm:pit}, with $\mu=\max(\mu_0,2^t)=2^{O((\log s)^{3/4})}$ and grid $S=\{0,\dots,s\mu\}$. Top row: the deterministic algorithm runs in time $|S|^l\cdot 2^\mu\cdot\poly(s)\le\expTwo(\expTwo(K(\log s)^{3/4}))$. Bottom row: if $f\not\equiv 0$ escapes the test, Lemma~\ref{lem:ki} contradicts $\mathsf{H}(c)$.}
\label{fig:pit_pipeline}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:pit}]
Fix the constants $c>0$, $\mu_0\in\Z_{\ge 1}$ from $\mathsf{H}(c)$ and $\kappa\ge 1$ from Lemma~\ref{lem:ki}, and fix the single integer constant $A:=\lceil\kappa/c\rceil\in\Z_{\ge 1}$. Given an integer $s\ge 2$ and an arithmetic circuit $C$ over $\Z$ of encoding length at most $s$ computing $f$ of total degree $d_f\le s$ with coefficients of bit-length at most $s$, each variable referenced by $C$ contributes to its encoding length, so $f$ depends on at most $s$ variables; adding dummy variables, we view $f$ as a polynomial in $n=s$ variables.

Let $L:=\lceil\log s\rceil\in\Z_{\ge 1}$ (the bit-length of $s-1$), let $t\in\Z_{\ge 1}$ be the least integer satisfying $t^4\ge(AL)^3$ (found by exact integer arithmetic in $\poly(\log s)$ time), and define
\[
\mu:=\max(\mu_0,\;2^t).
\]
Set $m:=\mu^2$ and $p:=\PERM_\mu$, a multilinear polynomial in $m$ variables of degree $d_p=\mu$ with coefficients in $\{0,1\}$ (bit-length $1\le s$). By choice of $\mu$, we have $\mu\ge\mu_0$ and $(\log\mu)^{4/3}\ge t^{4/3}\ge AL\ge(\kappa/c)\log s$, whence
\begin{equation}\label{eq:lb_vs_skappa}
\mu^{c(\log\mu)^{1/3}}=\expTwo\bigl(c(\log\mu)^{4/3}\bigr)\ge\expTwo(\kappa\log s)=s^\kappa.
\end{equation}
Moreover, $(t-1)^4<(AL)^3$ implies $t<(A(\log s+1))^{3/4}+1\le(A\log s)^{3/4}+A^{3/4}+1$ (since $(u+v)^{3/4}\le u^{3/4}+v^{3/4}$), so $\mu=O(\expTwo((A\log s)^{3/4}))$ and $m=\mu^2=2^{O((\log s)^{3/4})}=s^{o(1)}$. Hence there exists an integer threshold $s_0=s_0(A,\mu_0)\ge 4$ such that for all $s\ge s_0$ we have $\log s<m<s$ and $s\mu+1\le s^2$. (The algorithm is completely uniform, depending only on the three fixed integer constants $A,\mu_0,s_0$.)

\emph{Small inputs ($s<s_0$).} Evaluate $C$ directly on every grid point $a\in\{0,1,\dots,s\}^s$ modulo $2^{B_0}$, where $B_0:=3s+s\lceil\log s\rceil+2$. Since $f$ has at most $\binom{2s}{s}\le 2^{2s}$ monomials of degree at most $s$ and coefficients of magnitude at most $2^s$, at every $a\in\{0,\dots,s\}^s$ we have $|f(a)|\le 2^{2s}\cdot 2^s\cdot s^s=2^{3s+s\log s}<2^{B_0-1}$. Thus $f(a)\equiv 0\pmod{2^{B_0}}$ if and only if $f(a)=0$, and by standard multivariate polynomial nonvanishing on a grid of side $s+1>d_f$, $f\equiv 0$ if and only if all $(s+1)^s$ values vanish. Because $s<s_0$, this takes deterministic $O_{c,\kappa,\mu_0}(1)$ time.

\emph{Large inputs ($s\ge s_0$).} Construct the set system $S_1,\dots,S_s\subseteq[l]$ of Lemma~\ref{lem:design} with $n=s$, $m=\mu^2$, and $l<2m^2=2\mu^4$. Set $S:=\{0,1,\dots,s\mu\}$, so $|S|=s\mu+1>d_f d_p$ and $|S|\le s^2$, and set
\[
B:=3s + s\mu\lceil\log(s\mu^2)\rceil + 2 = O(s^{3/2}\log s).
\]
The algorithm enumerates every $a\in S^l$. For each $a$:
\begin{enumerate}\setlength{\itemsep}{2pt}
\item For each $i=1,\dots,s$, compute $v_i:=\PERM_\mu(a|_{S_i})$ (viewing $a|_{S_i}$ as a $\mu\times\mu$ matrix with entries in $\{0,\dots,s\mu\}$) using Ryser's formula~\cite{Rys63}:
\[
\PERM_\mu(M)=(-1)^\mu\sum_{T\subseteq[\mu]}(-1)^{|T|}\prod_{r=1}^\mu\sum_{j\in T} M_{r,j},
\]
which performs $O(2^\mu\mu^2)$ arithmetic operations on $O(\mu\log(s\mu))$-bit integers, in $2^\mu\poly(\mu,\log s)$ bit operations.
\item Evaluate the circuit $C$ at $v=(v_1,\dots,v_s)$ modulo $2^B$ (reducing each input $v_i$ and each binary constant of $C$ modulo $2^B$, and carrying out all $+,-,\times$ gates in $\Z/2^B\Z$).
\end{enumerate}
Output ``$f\equiv 0$'' if every $a\in S^l$ gives $0\pmod{2^B}$, and ``$f\not\equiv 0$'' otherwise.

\emph{Correctness.} Each coordinate of $v=\NW^{\PERM_\mu}(a)$ satisfies $0\le v_i\le\mu!(s\mu)^\mu\le(s\mu^2)^\mu$. Since $f$ has $s$ variables, degree at most $s$, at most $\binom{2s}{s}\le 2^{2s}$ monomials, and coefficients of magnitude at most $2^s$, we obtain
\[
|f(v)|\le 2^{2s}\cdot 2^s\cdot\bigl((s\mu^2)^\mu\bigr)^s = 2^{3s+s\mu\log(s\mu^2)} < 2^{B-1}.
\]
Because reduction modulo $2^B$ is a ring homomorphism $\Z\to\Z/2^B\Z$, the evaluation at $v$ equals $f(v)\bmod 2^B$, which is $0$ if and only if $f(v)=0$ (even though intermediate gates of $C$ may compute integers of doubly exponential magnitude, as in~\cite[Theorem~7.7]{KI04}). If $f\equiv 0$, every evaluation is $0$. Conversely, if $f\not\equiv 0$ and every evaluation is $0$, then $f(\NW^{\PERM_\mu}(a))=0$ for all $a\in S^l$. Taking $b:=s$, we have $\max(m,n,d_f,d_p,s,b)\le s$, so Lemma~\ref{lem:ki} gives an arithmetic circuit over $\Q$ computing $\PERM_\mu$ with at most $s^\kappa$ gates. By~\eqref{eq:lb_vs_skappa}, this circuit has at most $\mu^{c(\log\mu)^{1/3}}$ gates with $\mu\ge\mu_0$, contradicting $\mathsf{H}(c)$.

\emph{Running time.} Constructing $S_1,\dots,S_s$ takes $\poly(s)$ time. For each of the $|S|^l\le (s^2)^{2\mu^4}=2^{4\mu^4\log s}$ tuples $a\in S^l$, computing $\NW^{\PERM_\mu}(a)$ and evaluating $C$ modulo $2^B$ takes $s\cdot 2^\mu\poly(s)+\poly(s,B)=2^\mu\poly(s)$ time. Hence the total deterministic time for $s\ge s_0$ is bounded by $2^{4\mu^4\log s+\mu+O(\log s)}$. Since $\mu=O(\expTwo((A\log s)^{3/4}))$, we have
\[
4\mu^4\log s+\mu+O(\log s)=O\Bigl(\expTwo\bigl(4A^{3/4}(\log s)^{3/4}+\log\log s\bigr)\Bigr)\le\expTwo\bigl(K(\log s)^{3/4}\bigr)
\]
for a constant $K>0$ depending only on $c,\kappa,\mu_0$ (chosen large enough to cover the $O_{c,\kappa,\mu_0}(1)$ time for $s<s_0$ as well). Thus the algorithm runs in deterministic time $\expTwo(\expTwo(K(\log s)^{3/4}))$.
\end{proof}

\FloatBarrier
\section{Proof of \texorpdfstring{Theorem~\ref{thm:exact}}{Theorem 2}: Exact Matching and abelian group labels}

How does finding a perfect matching with a prescribed red-edge count or label sum reduce to testing whether a polynomial is identically zero? Assigning each edge $e$ a formal variable $x_e$ tagged by its group label $w(e)$ inside a skew-symmetric matrix turns the Pfaffian into a generating polynomial whose $\gamma^*$-component sums distinct squarefree monomials, one for each valid matching of label sum $\gamma^*$; because distinct matchings yield distinct monomials, no cancellation can occur, so that polynomial is nonzero if and only if a valid matching exists. We unify all three parts of Theorem~\ref{thm:exact} through a single division-free Pfaffian circuit over the integral group ring $\Z[\Gamma]$.

\begin{proposition}[Group-ring Pfaffian circuit]\label{prop:pfaffian}
Let $G=(\{1,\dots,n\},E)$ be a graph with $n\ge 2$ even, let $\Gamma=\Z_{q_1}\times\cdots\times\Z_{q_r}$ be a finite abelian group (given by cyclic orders $q_1,\dots,q_r\ge 2$, or $r=1,q_1=1$ when $|\Gamma|=1$), let $w:E\to\Gamma$ be an edge labeling, and let $\gamma^*\in\Gamma$. In deterministic $\poly(n,|\Gamma|)$ time one can construct an arithmetic circuit $C_{\gamma^*}$ over $\Z$, using only constants in $\{0,\pm 1\}$, of encoding length $s=\poly(n,|\Gamma|)$, that computes a polynomial $P_{\gamma^*}(x)\in\Z[\{x_e:e\in E\}]$ of total degree at most $n/2$ (homogeneous of degree $n/2$ when nonzero) with all coefficients in $\{-1,0,1\}$ such that $P_{\gamma^*}\not\equiv 0$ if and only if $G$ has a perfect matching $M$ with $\sum_{e\in M}w(e)=\gamma^*$.
\end{proposition}

\begin{proof}
Let $A:=\Z[\Gamma]$ be the integral group ring of $\Gamma$, a commutative ring with $\Z$-basis $\{e_\gamma:\gamma\in\Gamma\}$, multiplicative identity $e_0$, and multiplication $e_\alpha e_\beta=e_{\alpha+\beta}$. Introduce one indeterminate $x_e$ for each edge $e\in E$, and form the $n\times n$ skew-symmetric \emph{Tutte matrix} $T$ over $A[x]$ defined for $u<v$ by
\[
T_{uv}:=\begin{cases}
x_e\,e_{w(e)} & \text{if } e=\{u,v\}\in E,\\
0 & \text{otherwise},
\end{cases}
\qquad T_{vu}:=-T_{uv},\qquad T_{uu}:=0.
\]
The Pfaffian of a skew-symmetric $n\times n$ matrix of indeterminates is the universal integer polynomial $\Pf(Z)=\sum_{M}\sgn(M)\prod_{\{u,v\}\in M,\,u<v} Z_{uv}$, where the sum runs over all perfect matchings $M$ of the complete graph $K_n$ and $\sgn(M)\in\{\pm 1\}$ is the sign of the matching permutation. Evaluating this universal identity in the commutative ring $A[x]$ gives
\[
\Pf(T)=\sum_{M\in\mathcal{M}(G)}\sgn(M)\left(\prod_{e\in M} x_e\right)e_{w(M)}
=\sum_{\gamma\in\Gamma} P_\gamma(x)\,e_\gamma,
\]
where $\mathcal{M}(G)$ is the set of perfect matchings of $G$, $w(M):=\sum_{e\in M}w(e)\in\Gamma$, and
\[
P_\gamma(x):=\sum_{\substack{M\in\mathcal{M}(G)\\ w(M)=\gamma}}\sgn(M)\prod_{e\in M} x_e\in\Z[x].
\]
Because distinct perfect matchings $M\neq M'$ have distinct edge sets, their squarefree monomials $\prod_{e\in M}x_e$ are pairwise distinct and cannot cancel. Hence every coefficient of $P_{\gamma^*}(x)$ lies in $\{-1,0,1\}$, $P_{\gamma^*}(x)$ has total degree at most $n/2$ (homogeneous of degree $n/2$ when nonzero), and $P_{\gamma^*}\not\equiv 0$ if and only if there exists $M\in\mathcal{M}(G)$ with $w(M)=\gamma^*$.

By Mahajan, Subramanya, and Vinay~\cite{MSV04}, the Pfaffian of an $n\times n$ skew-symmetric matrix has a uniform ($\mathsf{NC}$, hence deterministically $\poly(n)$-time constructible) division-free arithmetic circuit of size $\poly(n)$ using only $+$, $-$, $\times$, and constants $0,\pm 1$. Because it is division-free over $\Z$, it computes the universal formal polynomial $\Pf(Z)\in\Z[Z]$ and therefore evaluates identically to $\Pf(T)$ under the ring homomorphism $\Z[Z]\to A[x]$ sending $Z_{uv}\mapsto T_{uv}$, even though $A=\Z[\Gamma]$ has zero divisors when $|\Gamma|\ge 2$.

We expand this $A[x]$-circuit into a circuit over $\Z[x]$ by representing each element $u=\sum_{\gamma\in\Gamma}u_\gamma(x)\,e_\gamma$ of $A[x]$ as a tuple of $|\Gamma|$ wires $(u_\gamma)_{\gamma\in\Gamma}$:
\begin{itemize}\setlength{\itemsep}{2pt}
\item An input entry $T_{uv}=x_e e_{w(e)}$ places $x_e$ on wire $w(e)$ and $0$ on the other $|\Gamma|-1$ wires (and $-x_e$ on wire $w(e)$ for $T_{vu}$).
\item A scalar constant $c\in\{0,\pm 1\}$ places $c$ on the identity wire $0$ (corresponding to $e_0$) and $0$ on the remaining $|\Gamma|-1$ wires.
\item An addition $u+v$ (respectively subtraction $u-v$) in $A[x]$ is implemented coordinatewise by $|\Gamma|$ additions (respectively subtractions) in $\Z[x]$.
\item A multiplication $u\cdot v$ in $A[x]$ is convolution over $\Gamma$, $(u\cdot v)_\gamma=\sum_{\alpha+\beta=\gamma} u_\alpha v_\beta$, which uses $|\Gamma|^2$ multiplications and $|\Gamma|(|\Gamma|-1)$ additions in $\Z[x]$ (arranged as a balanced binary addition tree of depth $\lceil\log|\Gamma|\rceil$, preserving $\mathsf{NC}$ depth when $|\Gamma|\le n^C$).
\end{itemize}
Because $q_1,\dots,q_r\ge 2$ (or $r=1,q_1=1$), we have $r\le\max(1,\log|\Gamma|)$, so every group element has bit-length $O(\log(|\Gamma|+1))$ and enumerating all $|\Gamma|=\prod_{i=1}^r q_i$ elements and their group sums $\alpha+\beta$ takes $\poly(|\Gamma|)$ time. Selecting the output wire indexed by $\gamma^*$ yields the desired circuit $C_{\gamma^*}$ over $\Z$ with constants in $\{0,\pm 1\}$, gate count $O(|\Gamma|^2\poly(n))$, and encoding length $s=O(|\Gamma|^2\log(|\Gamma|+1)\poly(n))=\poly(n,|\Gamma|)$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  inb/.style={draw=boxEdge, fill=boxFill, rounded corners=2pt, align=center, font=\scriptsize, inner sep=3.5pt, text width=3.45cm},
  midb/.style={draw=okEdge, fill=okFill, rounded corners=2pt, align=center, font=\scriptsize, inner sep=4pt, text width=4.2cm},
  arr/.style={-{Stealth[length=4.5pt]}, thick, draw=boxEdge}
]
\node[inb] (em) {Exact Matching\\$\Gamma=\Z_{n/2+1}$, $w=\mathbf{1}_R$};
\node[inb, below=0.18cm of em] (wt) {Integer weights $|w|\le W$\\$\Gamma=\Z_{nW+1}$, shift $+W$};
\node[inb, below=0.18cm of wt] (gp) {Abelian group $\Gamma$\\$|\Gamma|\le n^{O(1)}$};

\node[midb, right=0.55cm of wt] (pf) {Tutte matrix $T$ over $\Z[\Gamma][x]$;\\division-free~\cite{MSV04} Pfaffian circuit\\expanded to $|\Gamma|$ wires per gate\\(all constants in $\{0,\pm 1\}$)};
\node[midb, right=0.55cm of pf] (pit) {Theorem~\ref{thm:pit} PIT oracle on $C_{\gamma^*}$\\(decision) + edge-deletion\\self-reduction ($\le n^2$ calls)\\$\Longrightarrow$ witness matching $M$};

\draw[arr] (em.east) -- ([yshift=7pt]pf.west);
\draw[arr] (wt.east) -- (pf.west);
\draw[arr] (gp.east) -- ([yshift=-7pt]pf.west);
\draw[arr] (pf.east) -- (pit.west);
\end{tikzpicture}
\caption{Unified proof of Theorem~\ref{thm:exact}. Exact Matching (with indicator label $w=\mathbf{1}_R$) and polynomially bounded integer weights embed directly into cyclic groups $\Z_{n/2+1}$ and $\Z_{nW+1}$, allowing Proposition~\ref{prop:pfaffian} to produce a $\{0,\pm 1\}$-constant circuit for $P_{\gamma^*}(x)$ in all three cases.}
\label{fig:pfaffian_reduction}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
If $n$ is odd, $G$ has no perfect matching and we immediately output ``no.'' Assume henceforth that $n\ge 2$ is even.

\emph{Part~\textup{(c)} (Finite abelian group labels).} Construct the circuit $C_{\gamma^*}$ of Proposition~\ref{prop:pfaffian} in deterministic $\poly(n,|\Gamma|)$ time, and let $s\ge\max(n,2)$ bound its encoding length ($s=\poly(n,|\Gamma|)$), which also bounds its degree $n/2$ and coefficient bit-length~$1$. Applying Theorem~\ref{thm:pit} to $(s,C_{\gamma^*})$ decides whether $P_{\gamma^*}\not\equiv 0$---and hence whether $G$ has a perfect matching of label sum $\gamma^*$---in total deterministic time
\[
\poly(n,|\Gamma|)+\expTwo\bigl(\expTwo(K(\log s)^{3/4})\bigr)\le\expTwo\bigl(\expTwo(K_1(\log(n+|\Gamma|))^{3/4})\bigr),
\]
for a constant $K_1>0$ absorbing both $\log s=O(\log(n+|\Gamma|))$ and the $\poly(n,|\Gamma|)$ circuit-construction time.

To recover a witness matching when the decision answer is ``yes,'' initialize $H:=G$ and iterate once over all edges $e\in E(G)$: test whether $H\setminus\{e\}$ still has a perfect matching of label sum $\gamma^*$; if so, update $H\leftarrow H\setminus\{e\}$, and otherwise retain $e$. By induction, $H$ always contains at least one valid perfect matching $M$. When the loop terminates, we claim $E(H)=M$. Indeed, if some edge $e\in E(H)\setminus M$ remained, then at the step when $e$ was tested, the current graph $H'\supseteq H$ contained $M$, which avoids $e$; thus $H'\setminus\{e\}$ admitted the valid matching $M$ and $e$ would have been deleted, a contradiction. Hence the final edge set $E(H)$ is a valid perfect matching with label sum $\gamma^*$. This self-reduction makes at most $|E|+1\le n^2$ calls to the decision procedure, and multiplying by $n^2$ is absorbed into a slightly larger constant $K_2>K_1$, giving time at most $\expTwo(\expTwo(K_2(\log(n+|\Gamma|))^{3/4}))$.

\emph{Part~\textup{(a)} (Exact Matching).} If $k<0$ or $k>n/2$, output ``no.'' Otherwise apply part~(c) with the cyclic group $\Gamma:=\Z_{n/2+1}$ ($|\Gamma|=n/2+1\ge 2$), labels $w(e):=1$ for $e\in R$ and $w(e):=0$ for $e\notin R$, and target $\gamma^*:=k\bmod(n/2+1)$. Since every perfect matching $M$ has $n/2$ edges, its red-edge count $|M\cap R|$ lies in $\{0,1,\dots,n/2\}$, so $|M\cap R|=k$ if and only if $w(M)=\gamma^*$ in $\Z_{n/2+1}$. Moreover, $n+(n/2+1)\le n^2$ for all $n\ge 2$, so $\log(n+|\Gamma|)\le 2\log n$.

\emph{Part~\textup{(b)} (Bounded integer weights).} Reject immediately by a binary length check if $|k|>(n/2)W$. Otherwise shift every edge weight to $w'(e):=w(e)+W\in\{0,1,\dots,2W\}$ and shift the target to $k':=k+(n/2)W\in\{0,1,\dots,nW\}$, and apply part~(c) with $\Gamma:=\Z_{nW+1}$ ($|\Gamma|=nW+1$) and target $\gamma^*:=k'\bmod(nW+1)$. Every perfect matching $M$ satisfies $0\le w'(M)\le (n/2)(2W)=nW$, so $w(M)=k$ if and only if $w'(M)=k'$, which holds if and only if $w'(M)\equiv\gamma^*\pmod{nW+1}$. Since $n+(nW+1)\le(n+W)^2$ for all $n\ge 2$ and $W\ge 0$, we have $\log(n+|\Gamma|)\le 2\log(n+W)$.

Choosing a constant $K'>2^{3/4}K_2$ sufficiently large (absorbing also the $\poly(n)$ and $\poly(n,\log(W+2))$ preprocessing overhead of parts~(a) and~(b)) yields the stated uniform bound for all three parts~(a)--(c); whenever $W\le n^C$ or $|\Gamma|\le n^C$, $\log(n+W)$ and $\log(n+|\Gamma|)$ are $O_C(\log n)$, yielding $\expTwo(\expTwo(K'_C(\log n)^{3/4}))=2^{n^{o(1)}}$.
\end{proof}

\begin{remark}[Stronger permanent lower bounds and derivation of Theorem~\ref{thm:mainA}(b)]\label{rem:o26}
Using the stronger bound of~\cite[Theorem~1.1]{O26} in place of $\mathsf{H}(c)$---namely, for some constant $c_O>0$ and all $\mu\ge N_0(0)$, every exact (ordinary, non-border) arithmetic circuit over $\Q$ computing $\PERM_\mu$ has at least $\exp(c_O(\ln\mu)^2/(\ln\ln\mu)^2)$ gates---improves the deterministic running time as follows. For every $\mu\ge 3$, we have $\ln\mu=(\ln 2)\log\mu$, and therefore $0<\ln\ln\mu=\ln((\ln 2)\log\mu)<\ln\log\mu=(\ln 2)\log\log\mu$, whence
\[
\log\exp\!\Bigl(\frac{c_O(\ln\mu)^2}{(\ln\ln\mu)^2}\Bigr)
=\frac{c_O(\ln 2)(\log\mu)^2}{(\ln\ln\mu)^2}
>\frac{c_O}{\ln 2}\cdot\frac{(\log\mu)^2}{(\log\log\mu)^2}
>c_O\,\frac{(\log\mu)^2}{(\log\log\mu)^2}.
\]
Moreover, every circuit of size $\le s^\kappa$ from Lemma~\ref{lem:ki} (with universal reconstruction exponent $\kappa\ge 1$) is an exact arithmetic circuit of size $\le s^\kappa$ in the model of~\cite{O26} (where variables and scalars are free). Set $C_1:=\max(4,\lceil\sqrt{\kappa/c_O}\rceil)$, $L:=\lceil\log s\rceil$, $D:=\lceil\log\log(s+2)\rceil\ge 1$, let $t\ge 4$ be the least integer with $t^2\ge C_1^2 L D^2$, and set $\mu:=\max(N_0(0),\,2^t)$. Since $t\le C_1 L^{1/2}D+1=O((\log s)^{1/2}\log\log(s+2))$, we have $\log t\le\frac{1}{2}\log\log s+\log\log\log s+O(1)$, so there exists a threshold $s_1=s_1(c_O,\kappa,N_0(0))\ge 4$ such that for all $s\ge s_1$ we have $2^t\ge N_0(0)$ (hence $\log\mu=t$), $\log t\le\log\log(s+2)\le D$, $\log s<m=\mu^2<s$, and $s\mu+1\le s^2$. For every $s\ge s_1$,
\[
\frac{c_O(\log\mu)^2}{(\log\log\mu)^2}
=\frac{c_O\,t^2}{(\log t)^2}
\ge\frac{c_O\,C_1^2 L D^2}{D^2}
=c_O\,C_1^2 L
\ge\kappa\log s,
\]
so $\exp(c_O(\ln\mu)^2/(\ln\ln\mu)^2)>\expTwo(c_O(\log\mu)^2/(\log\log\mu)^2)\ge s^\kappa$, supplying the exact analogue of~\eqref{eq:lb_vs_skappa}. Handling $s<s_1$ by the brute-force grid check in $O(1)$ time and $s\ge s_1$ by the same algorithm as in the proof of Theorem~\ref{thm:pit} (with total time $2^{4\mu^4\log s+\mu+O(\log s)}$) yields deterministic time $\expTwo(\expTwo(K''(\log s)^{1/2}\log\log(s+2)))$ for PIT (all $s\ge 2$) and $\expTwo(\expTwo(K'''(\log N)^{1/2}\log\log(N+2)))$ in Theorem~\ref{thm:exact}, where $N=n$ in~(a), $N=n+W$ in~(b), and $N=n+|\Gamma|$ in~(c). Whenever $W\le n^C$ or $|\Gamma|\le n^C$, this specializes to $\expTwo(\expTwo(K'''_C(\log n)^{1/2}\log\log(n+2)))$, establishing Part~\textup{(b)} of Theorem~\ref{thm:mainA}. The $+2$ shift in $s+2$ and $N+2$ prevents the degeneracy $\log\log 2=0$ at $s=2$ or $N=2$. Because the Lean~4 files of~\cite{A26} formalize $\mathsf{H}(c)$ in full whereas those of~\cite{O26} formalize the qualitative superpolynomial statement rather than the explicit $(\ln\mu)^2/(\ln\ln\mu)^2$ rate, we state Theorems~\ref{thm:pit} and~\ref{thm:exact} directly in terms of $\mathsf{H}(c)$.
\end{remark}

\begin{remark}[Alternative interpolation proof for Theorem~\ref{thm:exact}(a) and~(b)]
For Exact Matching and bounded integer weights, one can alternatively define $T_{uv}=x_e y^{w'(e)}$ over $\Z[x,y]$ (forming $j^{w'(e)}$ by repeated squaring) and recover $D\cdot P_{k'}(x)$ with $D=(nW)!$ by Lagrange interpolation of $\Pf(T)|_{y=j}$ at $j=0,1,\dots,nW$, yielding circuits with $O(nW\log(nW+2))$-bit integer multipliers. The group-ring reduction above avoids factorials altogether, keeps all circuit constants in $\{0,\pm 1\}$, and handles arbitrary polynomial-order finite abelian groups in the same framework.
\end{remark}

\section*{Discussion}

Theorems~\ref{thm:pit} and~\ref{thm:exact} sharpen the $2^{n^\varepsilon}$ bounds (for each fixed $\varepsilon>0$), which~\cite[Theorem~7.7(i)]{KI04} and~\cite{MSV04} yield from~\cite{A26}, uniformly into the $2^{n^{o(1)}}$ band, and extend deterministic subexponential algorithms, via the group-ring Pfaffian construction, to arbitrary polynomial-order finite abelian groups (Theorem~\ref{thm:mainA}).

How far deterministic time can be pushed beyond $2^{n^{o(1)}}$ depends both on stronger permanent lower bounds and on new derandomization ideas. Proving an exponential permanent lower bound $2^{\mu^{\Omega(1)}}$ would place low-degree integer PIT and Exact Matching in deterministic quasi-polynomial time $2^{\poly(\log n)}$ via~\cite[Theorem~7.7(ii)]{KI04}, whereas placing Exact Matching in deterministic $\mathsf{P}$ (even for $\Gamma=\Z_3$ or on bipartite graphs) remains open and appears to lie beyond black-box Nisan--Wigderson derandomization~\cite[Section~7.3, p.~38]{KI04}. Formalizing the full quantitative $\exp(c_O(\ln\mu)^2/(\ln\ln\mu)^2)$ rate of~\cite{O26} in Lean~4 would also discharge the assumed input to the formalized evaluation-count and correctness ingredients of Remark~\ref{rem:o26} (leaving deterministic running-time bounds outside Lean, as for Theorem~\ref{thm:mainA}(a)).

Finally, Proposition~\ref{prop:pfaffian} relies on commutativity of $\Z[\Gamma]$ so that the division-free Pfaffian circuit evaluates validly over $\Z[\Gamma][x]$, and requires $|\Gamma|$ (or $W$) to be polynomially bounded so that the expanded circuit has polynomial encoding length. Extending deterministic subexponential algorithms to non-abelian group labels, or to binary-encoded edge weights $W=2^{\Omega(n)}$ (where even randomized polynomial time remains unknown for Exact Matching), remains open.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

{\footnotesize\raggedright

}

\end{document}